%% file: rank-six.tex
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs,longtable,array}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}\newcommand{\R}{\mathbb R}
\newcommand{\vol}{\operatorname{vol}_{\Z}}
\newcommand{\pos}{\operatorname{pos}}\newcommand{\rank}{\operatorname{rank}}
\newcommand{\relint}{\operatorname{relint}}\newcommand{\cl}{\operatorname{cl}}
\newcommand{\eps}{\varepsilon}
\newcommand{\leanrepo}{https://github.com/chris-hadad/KttRankSix}
\newcommand{\editiontag}{rank-six-2026-12-v2}
\newcommand{\editionline}{This edition is the text of 25 September 2026,
amended in December 2026. Appendix~\ref{app:amendments} lists what the
amendment changed.}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\resultsblob}{https://github.com/chris-hadad/lr-stretching-results/blob/\editiontag}
\title{Coefficient positivity of stretched Littlewood--Richardson polynomials\\
for partitions of length at most six}
\author{Chris Hadad}
\date{25 September 2026, amended December 2026}
\begin{document}
\maketitle
\begin{center}\small
\editionline
\end{center}
\begin{abstract}
\setlength{\emergencystretch}{1em}
We prove coefficient positivity at partition length at most six by an exact
computer-assisted argument for stretched Littlewood--\allowbreak Richardson
polynomials. This is the case of length at most six, with explicit lower
bounds, of the King--Tollu--Toumazet positivity conjecture, for which a recent
preprint reports counterexamples: in its main theorem at length 372 and 374,
and in further examples at lengths down to 73.
The argument uses the original hive lattice at every boundary and actual
dimension. Its decisive step is a realizability restriction on a complete
refined normal-cycle certificate: a normal support whose universal tight-row
closure has excessive interior rank cannot carry a face of the required
dimension. Its sign constraint may therefore be omitted, while the complete
balanced coefficient identity is retained. In rank six this permits an exact
rational correction of every contributing edge weight and yields
\(c_1\geq (1/2000000)\sum_E\vol(E)\).
We assemble the higher-coefficient certificates in the same conventions and
give a small independent computation of the top coefficients. Together with
the analytic argument, the complete finite checks establish strict positivity of every coefficient through the
actual degree for a nonempty hive. We separate the geometric
proof, exact finite premises, certificate verification, and regeneration costs.
The account also explains the scalar-compression and lattice algorithms that
make the computation practical, and records the substantial AI contributions
and the limits of their independent checks.
We additionally prove a constructive legal-realization converse for retained
physical branches and give a complete 103-identity presentation of rank-six
hive-face closure, certified by short propositional proofs.
This edition adds an account of which parts of the argument hold at every
length, what length six supplies, and what a negative linear coefficient at
some length would imply for the method; states and justifies steps that the
first edition used without stating them; and records the
status of a Lean formalization that ended before an unconditional
kernel-checked proof.
\end{abstract}
\tableofcontents

\section{Statement and mathematical contribution}
Let \(\lambda,\mu,\nu\) be nonnegative integral partitions with
\(|\lambda|=|\mu|+|\nu|\). Throughout, \(\lambda\) is the outer partition.
For positive integers \(t\), write
\[
 P_{\lambda,\mu,\nu}(t)=c^{t\lambda}_{t\mu,t\nu}.
\]
These values agree with a polynomial in \(t\) by stretching polynomiality
\cite[Corollary~4.2]{rassart}. For \(c^\lambda_{\mu,\nu}>0\), King, Tollu and
Toumazet record this result, citing its proofs \cite[Theorem~2.5]{ktt}; they
do not prove it.
The coefficients discussed here are its ordinary monomial
coefficients, rather than its values at integers or coefficients in a binomial
basis. The King--Tollu--Toumazet conjecture \cite{ktt} asserts their nonnegativity without
a restriction on the partition lengths. The trimmed length of a partition is
its number of nonzero parts, and the rank of a triple is the maximum trimmed
length of \(\lambda,\mu,\nu\); when \(c^\lambda_{\mu,\nu}>0\), \(\mu\) and \(\nu\) lie
inside \(\lambda\), so the rank is the number of parts, or rows, of
\(\lambda\). A recent preprint reports
counterexamples at high rank; Section~\ref{sec:status} records what is known
of that claim.

\begin{theorem}[Rank-six coefficient positivity]\label{thm:main}
Suppose that the maximum trimmed length of \(\lambda,\mu,\nu\) is at most
six, and let \(H\) be their original hive polytope. If \(H\) is nonempty
and \(d=\dim H\), then
\[
 P_{\lambda,\mu,\nu}(t)=\sum_{k=0}^{d}c_k t^k,
 \qquad c_0=1,\qquad c_k>0\quad(1\leq k\leq d).
\]
All coefficients above \(d\) vanish. An empty positive-stretch family has
the zero polynomial. A point hive, including the all-empty triple, has
polynomial one.
\end{theorem}

The strengthened strict statement uses the small top-coefficient computation
in Section~\ref{sec:finite} together with the lower-coefficient certificates.
It is an assembly of analytic theorems and exact finite computations, not a
formal proof checked by a proof assistant. The release includes every
finite input and verifier identified in Section~\ref{sec:verification}.

For an actual face \(F\), \(\vol(F)\) denotes Lebesgue measure normalized
by the saturated lattice \(\Z^{10}\cap\operatorname{lin}(F-F)\); it is not
multiplied by \((\dim F)!\). More precisely, the proof gives
\begin{equation}\label{eq:bounds}
 c_k(H)\ \geq\ \eps_k\sum_{\substack{F\text{ an actual face of }H\\\dim F=k}}
 \vol(F),\qquad 1\leq k\leq9,
\end{equation}
with
\[
\begin{aligned}
(\eps_1,\ldots,\eps_6)&=
\left(\frac1{2000000},\frac1{200000000},\frac1{200000000},
\frac1{2000000},\frac1{2000000},\frac1{3000}\right),\\
(\eps_7,\eps_8,\eps_9)&=
\left(\frac1{144},\frac1{9},\frac1{2}\right).
\end{aligned}
\]
When \(d=10\), \(c_{10}=\vol(H)\), by the Ehrhart facts recalled in
Section~\ref{sec:model}. When \(d<k\), both the coefficient
and the face sum in \eqref{eq:bounds} vanish.

\subsection{Why a further step was needed}\label{sec:why}
Ferudun proved positivity through length five \cite{ferudun}. His proof
already uses exact normal corrections and the closure relations of two-face
polygons. The present work builds on that geometric approach and the
Berline--Vergne local Euler--Maclaurin formula \cite{bv}.
Pointwise nonnegativity of the uncorrected local weights is unavailable:
negative local weights occur even on actual hives in the five-part case
(an edge of local value \(-347/109824\) \cite[Proposition~11]{ferudun}).
Thus positive integer counts, polynomiality, and positivity of the highest
coefficients do not by themselves settle the remaining coefficients.

At length six the ambient hive dimension is ten. The linear coefficient
involves nine-dimensional normal cones and corrections on eight-normal
supports. Direct enumeration of boundary triples is an infinite problem;
even a complete bounded census cannot prove the all-size assertion. The
finite normal formulation removes that infinity but leaves a substantial
exact lattice calculation and a large correction system. Our earlier
unpruned correction search did not find a feasible field. This failure was
not a proof that its sufficient system was infeasible.

The decisive observation is that many independent normal supports cannot
contribute to an actual hive edge. Their tightness forces an additional
independent interior equality. The new restriction is justified by an exact
geometric lemma; it does not discard a constraint merely because its value
is negative. The complete correction identity continues to hold before any
sign condition is applied.

\subsection{What the proof adds and what it uses}
The principal contributions assembled here are the family-dependent
realizability criterion, a complete refinement-and-balance argument applicable
to hidden affine strata, the exact rank-six correction fields, and practical
original-lattice algorithms for their construction and verification.
The scalar computation also uses an odd-dimensional reciprocity reduction
with a finite-character correction for nontrivial lattice cosets.
The strengthened geometry identifies precisely which independent physical
branches occur for some legal integral boundary and compatible refinement,
at any rank. At rank six, a 103-identity calculus determines every tight-row
closure; a small propositional certificate proves its completeness without
an extreme-ray completeness oracle. The earlier 102 short identities first
fail at a generating set of cardinality six.
These are explicit constructions and specializations of classical local
Euler--Maclaurin, lattice, reciprocity, and finite Fourier methods; no claim
to have originated those classical methods is intended.

The finite-box result for seven parts and outer size at most thirty is a
separate theorem. The collection of results that accompanies this paper (the
results repository) preserves its proof and compares the
recent finite-cover preprint of Ghodsi \cite{ghodsi}. Neither bounded result
is a premise of Theorem~\ref{thm:main}. The theorem here leaves ordinary
rank seven open. Section~\ref{sec:status} records the status of unrestricted
KTT positivity. Novelty comparisons are
bounded literature checks, not a claim of exhaustive worldwide priority.

\subsection{The general conjecture since the first edition}\label{sec:status}
A preprint by Xin \cite{xin} claims triples whose linear coefficient is
negative, with outer partitions of 372 and 374 parts (its Theorem~1). If that
is correct, the King--Tollu--Toumazet positivity conjecture is false. The
examples, their construction and their proofs are the preprint's.

Two checks of that theorem were made in the project that produced this
paper, and their records use different words \cite{checkrecord}. The project's
verification work records the claim as ``not confirmed here''. Its rule,
fixed before any result, confirms a coefficient value only when two programs
built on materially different counting models rebuild it from the raw
triple. Three separately written programs reproduce both printed linear
coefficients exactly, and all three evaluate the preprint's kind of formula,
a Weyl-character sum. A program built on a different counting model agrees
with the character model on the counts at both triples for stretches \(1\)
to \(7\) and does not reach the linear coefficient. The project's counterexample search
records the claim as ``verified locally'': two programs of its own regenerate
both coefficients exactly. Measured against the verification work's rule,
those two programs are further implementations of the preprint's model, not
a second model. Four internal AI readings of the preprint's proof, by two
model families, located no defect, and nothing computed in either check
contradicts the claim. These checks are internal: they are not a proof, a
formal verification or an external review. The checks described here
concern the preprint's Theorem~1; its Theorems~2--5 were not checked.

What the present paper contributes to this question is a lower bound: by
Theorem~\ref{thm:main}, a triple with a negative coefficient has rank at
least seven. The least rank at which an ordinary coefficient can be negative
is unknown. Negative linear coefficients are also claimed far below rank
372. The preprint's smallest claimed example has 73 rows: it is one of the
further examples of its Appendix~B, not part of Theorem~1, and the preprint
places its linear coefficient in \((-5,-4)\) \cite[\S B.1.3]{xin}. The
preprint does not determine the least number of rows at which a negative
coefficient occurs. For the 73-row example the counterexample search checked
the shape, the dimension of its polytope and the sign of the value deposited
with the preprint; it did not recompute that value. For two other examples
of the preprint, with 84 and 96 rows, one program written in the
verification work computes the whole polynomial and finds the linear
coefficient negative, about \(-20.758\) and \(-643.537\). The degrees,
coefficient signs and other printed quantities compared in the check record
agree with the preprint. These polynomial computations have not yet been
checked by a second method \cite{checkrecord}, and these examples are kept
apart from Theorem~1.
Section~\ref{sec:forced} explains which parts of the argument hold at every
rank, and why positivity through rank six is forced by a finite certificate
even though the linear coefficient is reported negative at high rank.

\section{Original hive, lattice, and local constants}\label{sec:model}
Put \(T_6=\{(i,j)\in\Z_{\geq0}^2:i+j\leq6\}\), and pad all partitions
to six parts. For a hive height function \(h:T_6\to\R\), use boundary values
\[
 h(i,0)=\sum_{a=1}^i\mu_a,\qquad
 h(0,j)=\sum_{a=1}^j\lambda_a,\qquad
 h(6-j,j)=|\mu|+\sum_{a=1}^j\nu_a.
\]
The balance identity makes the corner values consistent. The ten free
coordinates are the heights at
\[
(1,1),(1,2),(1,3),(1,4),(2,1),(2,2),(2,3),(3,1),(3,2),(4,1).
\]
Their lattice is \(L=\Z^{10}\), with its standard Euclidean metric.
For every elementary rhombus the sum at the two obtuse corners minus the
sum at the two acute corners is nonnegative. All 45 inequalities are kept.
After fixing the boundary they have the form
\begin{equation}\label{eq:rhombi}
 \rho_r(b,x)=\ell_r(b)+\langle n_r,x\rangle\geq0,
 \qquad 0\leq r<45,
\end{equation}
where \(b=(\lambda,\mu,\nu)\). Their interior restrictions give 42
distinct oriented primitive normal directions. Three directions have two
physical row preimages. Equal directions do not identify their boundary
offsets.

The hive correspondence identifies the number of integer points of
\(H_b\) with the LR coefficient \cite[Appendix~2]{kt}. In the boundary form used here it
is \cite[Proposition~2.2]{rassart}, after the two hive coordinates are
exchanged and Rassart's triple, whose outer partition is his \(\nu\), is
written \((\mu,\nu,\lambda)\) in the present notation; his three families of
hive conditions are the three rhombus types, and his integral hives have
nonnegative entries, as every integer
point of \(H_b\) does: for fixed \(i\) the heights \(h(i,j)\) are a
discretely concave function of \(j\), by the identity
\(A_{i,j-1}+B_{i+1,j-1}=2h(i,j)-h(i,j-1)-h(i,j+1)\) of
Section~\ref{sec:realization}, with nonnegative boundary values at both ends.
Homogeneous boundary scaling gives
\(H_{tb}=tH_b\) for \(t>0\). Stretching polynomiality implies that its Ehrhart
quasipolynomial has period one. The actual degree is \(\dim H_b\), which
may be smaller than ten. Padding is carried out in this original model;
no coordinate upper bound is substituted for the actual dimension.
The homogeneous recession system of the rhombus inequalities, with zero
boundary, has only the zero solution, so \(H_b\) is bounded. The argument,
given for every rank in the paragraph of the proof of
Theorem~\ref{thm:realization} that begins ``The hive is bounded'', uses only
the rhombus inequalities, so the sections below do not depend on that
theorem. Its vertices are rational, since the rows and the boundary values
are integral.

The actual degree and the constant term rest on three classical facts for a
lattice polytope \(Q\) (see, for example, \cite[Section~1]{fmp}): its Ehrhart
polynomial has degree \(\dim Q\), its leading coefficient is the relative
volume of \(Q\), normalized by the lattice in its affine span, and its
constant term is one. For a rational hive polytope they apply to an integral
dilate and are transferred by \eqref{eq:scaling} below. The constant term,
the vanishing of the coefficients above the actual degree, and the identity
\(c_d(H)=\vol(H)\) at the actual degree \(d\), in particular
\(c_{10}=\vol(H)\) when \(d=10\), come from these facts and not from
Section~\ref{sec:balance}, whose lemmas assume \(1\leq k<m\).

For a rational hive polytope, choose a positive integer \(s\) clearing all its
vertices. Its integral dilate satisfies
\begin{equation}\label{eq:scaling}
 c_k(sH)=s^k c_k(H),\qquad \vol(sF)=s^k\vol(F).
\end{equation}
These identities use period-one polynomiality, not continuity of arbitrary
Ehrhart coefficients under perturbation. The integral case has constant term
one; hence so does every nonempty period-one rational hive. This also
discharges the point and all-empty cases.

\begin{definition}[Complete local constant]
For an independent set \(I\) of \(q\) original normals, let
\(\sigma_I=\pos(n_i:i\in I)\). Its constant \(\alpha_I\) is the
Berline--Vergne dual local value at zero, with the saturated normal lattice
\(L^*\cap\operatorname{span}(\sigma_I)\) and the induced metric.
Equivalently, compute in the projected primal quotient lattice. The normal
generators must not be substituted for tangent generators.
\end{definition}

For actual integral faces the local Euler--Maclaurin formula expresses
\(c_k\) as the sum of their normalized volumes times these local values.
The precise analytic inputs are \cite[Propositions 12--13, Definition 22,
Corollary 23, Theorem 26]{bv}: quotient and ambient/subspace compatibility,
dual solid subdivision additivity, and the local coefficient formula.
In detail, Proposition~12 defines the local functions by their recursion;
Definition~22 and Corollary~23 give the dual form and its additivity under
subdivision; and Theorem~26 is the local formula for a polytope. Theorem~26
has no solidity hypothesis, so Proposition~13 (ambient/subspace
compatibility) is not needed for the local formula itself; it enters only in
the remark on nonpointed coarse cones in the proof of
Proposition~\ref{prop:identity}. The same work supplies further statements
the argument uses: lattice-translation invariance and equivariance under
lattice-preserving isometries \cite[Theorem~20(a),(b)]{bv}, analyticity of
the local functions at zero \cite[Proposition~18, Theorem~19(a)]{bv}, and
the extraction of Ehrhart coefficients from the local formula
\cite[Definition~25, Remark~28, Corollary~30(a)]{bv}. These statements
concern the local values of \cite{bv}; that they equal the values the
certificate computes, \(R_Q(S^{[0]})\) in Section~\ref{sec:scalar}, is
\cite[Definition~7.13 and Theorem~7.15]{bvasym}, and for simplicial cones
\cite[Remark~4.2]{bvasym}.
Section~\ref{sec:balance} gives the complete argument needed to use
simplicial constants without assuming the original polytope is simple or
full-dimensional.

\section{The complete refined normal cycle}\label{sec:balance}
The following construction works in \(L=\Z^m\) with a fixed rational
positive-definite metric. Let \(P\) be a nonempty bounded rational polytope
given by finitely many nonzero integral inward normals from a fixed list
\(N\). For coefficient statements assume that its Ehrhart counting function
is a polynomial, as it is for an integral polytope or an original hive.
The geometric refinement and balance lemmas themselves need no polynomiality
assumption. Fix \(1\leq k<m\), and put \(q=m-k\).

\begin{lemma}[Compatible refinement using original rows]\label{lem:fan}
The full ambient normal fan of \(P\) has a pointed simplicial refinement
\(\Gamma\) whose rays come from the original normal directions, including
when \(P\) has hidden affine equalities.
\end{lemma}
\begin{proof}
Replace each inequality \(b_r+\langle n_r,x\rangle\geq0\) by
\(b_r+\langle n_r,x\rangle+\delta a_r\geq0\), with all \(a_r>0\)
generic and \(\delta>0\) sufficiently small. The perturbed polytope is
full-dimensional, because any point of \(P\) now satisfies every row
strictly. It has the same zero recession cone and is bounded. Genericity
avoids the finite affine circuit degeneracies, so it is simple. Explicitly,
it suffices that \(c\cdot a\neq0\) for every circuit \(c\) of the row normals,
parallel physical rows included, and that \(\delta\) avoid the finitely many
values \(-(c\cdot b)/(c\cdot a)\): a dependent set of rows tight at one point
contains a circuit \(c\) with \(c\cdot b+\delta\,c\cdot a=0\). For hive rows
the proof of Theorem~\ref{thm:realization} makes a choice of this kind
explicitly, with an explicit amplitude.

Every perturbed vertex is given by an independent \(m\)-row basis of
original inequalities. There are only finitely many such bases. For every
basis feasible for arbitrarily small positive \(\delta\), its vertex
has a finite limit in \(P\), with the same basis tight. That limit is
an actual vertex, and its normal cone contains the perturbed vertex cone.
A common sufficiently small \(\delta\) handles every feasible basis.
The perturbed normal fan therefore refines the full ambient fan of \(P\).
Parallel physical rows retain their separate offsets; genericity selects
at most one over a fixed oriented normal on a simple face.
No lattice count of the perturbed polytope is used.
\end{proof}
The proof gives more than the statement, and Lemma~\ref{lem:support} uses
it: each \(q\)-cell of \(\Gamma\) is spanned by the normals of \(q\) original
rows, its defining rows, one over each of its directions; each relaxed
vertex has a limiting actual vertex at which its whole basis is tight; and
the relaxed vertex cone lies in the normal cone of that actual vertex.

For \(\sigma\in\Gamma\) of dimension \(q\), assign weight
\(w_\sigma=\vol(F)\) when \(\relint\sigma\) lies in the normal cone
\(C_F\) of an actual \(k\)-face \(F\), with \(\dim C_F=q\), and
assign weight zero otherwise. Each top-dimensional subdivision cell of
\(C_F\) receives the same full actual face volume.

For a \((q-1)\)-cone \(\tau\), let \(u_{\sigma/\tau}\) denote the
primitive generator of the image of \(\sigma\) in
\(L^*/(L^*\cap\operatorname{span}\tau)\).
\begin{lemma}[Complete primitive balance]\label{lem:balance}
For every \((q-1)\)-cone \(\tau\) of \(\Gamma\),
\begin{equation}\label{eq:balance}
 \sum_{\substack{\sigma\supset\tau\\\dim\sigma=q}}
 w_\sigma u_{\sigma/\tau}=0.
\end{equation}
\end{lemma}
\begin{proof}
We use three standard facts on normal cones: \(\dim C_F=m-\dim F\);
\(\operatorname{span}C_G=\operatorname{lin}(G-G)^\perp\); and if \(F\) is a
facet of \(G\), then \(C_G\) is a facet of \(C_F\). Indeed \(C_F\) is the
dual of the tangent cone of \(P\) at a relative-interior point of \(F\),
whose lineality space is \(\operatorname{lin}(F-F)\), so
\(\operatorname{span}C_F=\operatorname{lin}(F-F)^\perp\); and for a facet
\(F\) of \(G\), \(C_G=C_F\cap\operatorname{lin}(G-G)^\perp\) is the face of
\(C_F\) on which \(\langle\cdot,g-f\rangle\) vanishes, for any \(g\in
G\setminus F\) and \(f\in F\), of dimension one less.

If \(\relint\tau\) lies in a coarse cone of dimension \(q-1\), that
cone corresponds to an actual \((k+1)\)-face \(G\). Each adjacent
nonzero-weight cell corresponds to one facet \(F\) of \(G\) near
\(\relint\tau\). Put \(M_G=L\cap\operatorname{lin}(G-G)\).
Restriction \(L^*\to M_G^*\) is surjective because \(M_G\) is saturated;
its kernel is \(L^*\cap\operatorname{span}\tau\). For the primitive
facet conormal \(u\),
\(\operatorname{covol}(M_F)=\operatorname{covol}(M_G)\|u\|\), where
\(M_F=L\cap\operatorname{lin}(F-F)\) and \(\operatorname{covol}\) is the
Euclidean volume of a fundamental domain.
Indeed, extend a basis of its kernel by a lattice vector with \(u(v)=1\);
the extra perpendicular height is \(1/\|u\|\). The Euclidean facet
balance formula, divided by the common covolume, is exactly
\eqref{eq:balance}. That formula is Minkowski's relation for \(G\): the
Euclidean facet volumes \(\operatorname{vol}_{\R}(F)\) times the outer unit
facet normals \(\nu_F\) in \(\operatorname{lin}(G-G)\) sum to zero, since for each constant vector
field \(v\) on the affine hull of \(G\) the divergence theorem gives
\(\sum_F\operatorname{vol}_{\R}(F)\langle v,\nu_F\rangle=0\). An overall reversal from outward to inward normals
does not change the zero sum.

If \(\relint\tau\) lies inside a coarse \(q\)-cone, exactly two adjacent
\(q\)-cells in its span contribute. Their weights agree and their primitive
quotient directions are opposite. If it lies inside a coarse cone of larger
dimension, all adjacent \(q\)-cell weights are zero. These cases exhaust
the refinement, including coarse cones with lineality.
\end{proof}

For every independent \((q-1)\)-support \(J\), choose a rational linear
functional \(h_J\) on its quotient lattice, allowing the zero functional.
For \(I=J\cup\{i\}\), choose a saturated integer kernel basis \(M_J\)
of the original normal matrix. In its coordinates,
\begin{equation}\label{eq:primitive}
 u_{I/J}=\frac{M_J^T n_i}{\gcd\text{ of all coordinates of }M_J^T n_i}.
\end{equation}
Independence makes the denominator positive. Because the columns of
\(M_J\) are a basis of the saturated lattice \(L\cap\ker N_J\), restriction
to that lattice maps \(L^*\) onto its dual with kernel
\(L^*\cap\operatorname{span}(n_j:j\in J)\), as in the proof of
Lemma~\ref{lem:balance}. In the coordinates of \(M_J\) this identifies
\(L^*/(L^*\cap\operatorname{span}\sigma_J)\) with \(\Z^{k+1}\), carrying
\(n_i\) to \(M_J^Tn_i\). So \eqref{eq:primitive} is the primitive generator
\(u_{\sigma/\tau}\) of \eqref{eq:balance} for \(\sigma=\sigma_I\) and
\(\tau=\sigma_J\); Section~\ref{sec:finite} certifies the saturation of each
\(M_J\) used. Define
\begin{equation}\label{eq:beta}
 \beta_I=\alpha_I+\sum_{J\text{ a facet support of }I}h_J(u_{I/J}).
\end{equation}

Here and below a \(q\)-cell \(\sigma\) of \(\Gamma\) is the cone \(\sigma_I\)
spanned by the normals of its \(q\) directions \(I\)
(Lemma~\ref{lem:fan}), and \(\alpha_\sigma\), \(\beta_\sigma\) mean
\(\alpha_I\), \(\beta_I\). The facets \(\tau\) of \(\sigma\) are the cones
\(\sigma_J\) of the facet supports \(J\) of \(I\), with
\(u_{\sigma/\tau}=u_{I/J}\).

\begin{proposition}[Correction identity]\label{prop:identity}
For every such rational field \(h\),
\begin{equation}\label{eq:identity}
 c_k(P)=\sum_{\substack{\sigma\in\Gamma\\\dim\sigma=q}}w_\sigma\alpha_\sigma
       =\sum_{\substack{\sigma\in\Gamma\\\dim\sigma=q}}w_\sigma\beta_\sigma.
\end{equation}
\end{proposition}
\begin{proof}
First dilate to make \(P\) integral. On each actual normal cone, BV dual
solid valuation adds the local constants of all top-dimensional simplicial
cells; lower-dimensional intersections contribute zero in that fixed span.
For a nonpointed coarse cone, ambient/subspace compatibility identifies the
value with the transverse value in the actual affine hull. The local
Euler--Maclaurin formula gives the first equality. Insert
\eqref{eq:beta} and interchange the finite sums. The coefficient of every
functional \(h_J\) is the complete sum \eqref{eq:balance}, so all
corrections cancel. Transfer back using \eqref{eq:scaling}.
\end{proof}

\begin{corollary}\label{cor:all-support}
If \(\beta_I\geq\eps>0\) on every independent \(q\)-support, then
\(c_k(P)\geq\eps\sum_{\dim F=k}\vol(F)\).
\end{corollary}
\begin{proof}
All weights are nonnegative. Every actual \(k\)-face has at least one
top-dimensional normal subdivision cell: its normal cone \(C_F\) has
dimension \(q\), and \(\Gamma\) refines the normal fan, so some \(q\)-cell of
\(\Gamma\) has its relative interior in \(C_F\) and receives the weight
\(\vol(F)\). Sum \eqref{eq:identity}; use
\eqref{eq:scaling} for rational \(P\). Explicitly,
\(\sum_\sigma w_\sigma\beta_\sigma\geq\eps\sum_\sigma w_\sigma
\geq\eps\sum_{\dim F=k}\vol(F)\).
\end{proof}
This is a sufficient field criterion. Failure to find such a field does
not exhibit a polytope, much less a whole LR polynomial, with a negative
coefficient. Abstract nonnegative balanced weights need not be realizable
face-volume weights.

\section{Realizability pruning}\label{sec:pruning}
Consider a homogeneous polyhedral family
\(P_b=\{x:\rho_r(b,x)\geq0\}\), where each \(\rho_r\) is linear in
the combined boundary and interior coordinates. Let \(C\) be the cone
of all \((b,x)\) satisfying the physical inequalities; a larger cone
containing every permitted family member is also safe. For a physical row
set \(S\), set
\[
 C_S=C\cap\{\rho_r=0:r\in S\},\qquad
 \cl(S)=\{r:\rho_r\text{ vanishes identically on }C_S\}.
\]
Given independent normal directions \(I\), a \emph{physical branch}
chooses one original row above each direction. Retain \(I\) if at least
one such branch \(S\) has
\begin{equation}\label{eq:retained}
 \rank\{n_r:r\in\cl(S)\}=|I|.
\end{equation}
For a specified boundary this is a necessary support condition. The converse
below is existential: every retained physical branch occurs at some legal
integral boundary in some compatible refinement. It does not specify the
same boundary or refinement for different branches.

\begin{lemma}[Support of positive weights]\label{lem:support}
Every \(q\)-cell of the refinement in Lemma~\ref{lem:fan} with positive
weight has a retained physical branch.
\end{lemma}
\begin{proof}
Let \(\sigma\) contribute the volume of an actual \(k\)-face \(F\).
Choose its \(q\) defining physical rows in the relaxed polytope, and an
incident relaxed vertex whose independent \(m\)-row basis contains them.
Its limit is an actual vertex \(v\) of \(P_b\), with these rows tight.
For \(\xi\in\relint\sigma\subset\relint C_F\), minimization at \(v\)
shows \(v\in F\). Each selected normal belongs to \(C_F\), so its row
is constant on \(F\) and, being zero at \(v\), is tight on all of \(F\).

Let \(T(F)\) consist of all original rows tight on \(F\), including
every hidden affine equality. Then
\(S\subset T(F)\) and \(\rank_x T(F)=m-\dim F=q\). The second equality is
the equality-set fact of polyhedral theory: \(F\) is the set of points of
\(P_b\) at which every row of \(T(F)\) vanishes, and at a
relative-interior point of \(F\) every other row is strictly positive, so
\(F\) and the affine subspace cut out by \(T(F)\) have the same dimension.
A relative-interior point \((b,x)\) of \(F\) lies in \(C_S\).
Every row in \(\cl(S)\) vanishes there. Its restriction to \(F\) is a
nonnegative affine function, so vanishing at a relative-interior point
forces it to vanish identically. Therefore
\[
 S\subset\cl(S)\subset T(F),\qquad
 q\leq\rank_x\cl(S)\leq q.
\]
This proves \eqref{eq:retained} for the actual branch. Taking an existential
choice over all branches cannot discard it.
\end{proof}

\begin{theorem}[Family-dependent sign certificate]\label{thm:pruned}
If the field in \eqref{eq:beta} has \(\beta_I\geq\eps>0\) for every
retained independent \(q\)-support, then every nonempty period-one member
of the family satisfies
\[
 c_k(P_b)\geq\eps\sum_{\dim F=k}\vol(F).
\]
\end{theorem}
\begin{proof}
Proposition~\ref{prop:identity} holds for every field, regardless of sign.
Lemma~\ref{lem:support} puts every positive-weight cell in the retained
set. Excluded cells have weight zero and impose no sign condition.
Corollary~\ref{cor:all-support}'s final summation and rational scaling now
apply without altering any incidence or balance identity.
\end{proof}

For rank six, the universal cone uses 28 heights and all 45 original rhombi.
Its affine lineality has dimension three. Set
\(h(0,0)=h(1,0)=h(0,1)=0\); subtracting an affine height function gives
this gauge and leaves every rhombus slack unchanged. The resulting cone is
pointed and full-dimensional in 25 coordinates. Its 166 primitive extreme
rays provide an exact closure test: intersect the ray sets on which every
selected physical row is tight, and find every row vanishing on all the
surviving rays. If there is no surviving ray, the face is the origin and
every row belongs to its closure. Cone completeness must be verified; an
incomplete ray list could make this exclusion unsound.
Section~\ref{sec:closure-calculus} gives an alternative complete closure
certificate from feasible vectors and positive identities. Their 166 tight
masks agree exactly with the original classifier, and all six physical-row
symmetries preserve this set of masks. Either complete route certifies the
closure predicate used below.

For nine independent normals, compute an exact nonzero kernel vector
\(w\in\Q^{10}\). Condition~\eqref{eq:retained} is equivalent to every
closure row being orthogonal to \(w\): the nine normals span
\(w^\perp\), and \(\cl(S)\supset S\), so the closure normals have rank nine
exactly when all of them lie in \(w^\perp\). All branches over the three repeated
directions are checked. The six barycentric coordinate permutations preserve
physical rows, the cone, the original lattice and its metric. Thus the
predicate is invariant under that six-element group.

\input{geometry-strengthening}

\section{Exact scalar computation and its acceleration}\label{sec:scalar}
Let \(N\) be any independent \(q\)-row normal matrix. In normal-image
coordinates use
\[
 \Lambda=N\Z^{10},\quad I=[\Z^q:\Lambda],\quad
 G=NN^T,\quad Q=G^{-1}.
\]
Here \(Q\) is the metric that the standard metric of \(L\) induces on the
normal-image coordinates \(y=Nx\), the induced metric of
Section~\ref{sec:model}: the quotient of \(\R^{10}\) by \(\ker N\), with the
quotient norm, is isometric to \(\R^q\) with the norm
\((y^TQy)^{1/2}\), since the shortest \(x\) with \(Nx=y\) is
\(N^TG^{-1}y\). (In this section \(I\) denotes this index, not a support.)
Let \(d_i\) be the least positive integer with \(d_i e_i\in\Lambda\),
and \(\mathcal F=\Lambda\cap\prod_i[0,d_i)\). Unique reduction modulo
the primitive axes gives
\begin{equation}\label{eq:series}
 S(c)=\frac{\sum_{p\in\mathcal F}e^{\langle c,p\rangle}}
 {\prod_i(1-e^{d_i c_i})},\qquad
 |\mathcal F|=\frac{\prod_i d_i}{I}.
\end{equation}
Every fundamental numerator point is needed. Equal Gram matrices and equal
indices alone need not identify the full image lattice. Type reuse must
verify its original columns and exact row/ambient transport.

Let \(R_Q\) be the degree-preserving holomorphic projection for metric
\(Q\) \cite[Definition~7.9 and Remark~7.10]{bvasym}. The local constant is
\(\alpha_N=R_Q(S^{[0]})\), where \([0]\) means total homogeneous degree
zero \cite{bvasym,gpz}: by \cite[Definition~7.13 and Theorem~7.15]{bvasym}
the renormalized generating function of a cone satisfies the defining
recursion of the local functions of \cite{bv}, and for simplicial cones this
is \cite[Remark~4.2]{bvasym}. This projection precedes any one-variable
specialization. A Laurent constant on a generic ray is a different operation.

Two properties of \(R_Q\) are used below. On the rational functions that
occur here, the decomposition of \cite[Theorem~7.3]{bvasym} that defines
\(R_Q\) writes a function as a polynomial plus sums of terms
\(P/\prod_jv_j^{n_j}\), with the \(v_j\) linearly independent, every
\(n_j>0\), and \(P\) a polynomial in linear forms \(Q\)-orthogonal to the
\(v_j\) \cite[Lemma~7.6]{bvasym}. Such terms are polar germs in the sense
of \cite[Definition~2.3]{gpz}, so by the uniqueness in
\cite[Corollary~4.18]{gpz} \(R_Q\) is the projection onto holomorphic germs
along polar germs, and it is multiplicative on orthogonally variate germs
\cite[Corollary~4.20]{gpz}: \(R_Q(fg)=R_Q(f)R_Q(g)\) when \(f\) depends only
on linear forms in a subspace and \(g\) only on forms \(Q\)-orthogonal to
it. Second, the summands of that decomposition are spanned by homogeneous
functions, so by uniqueness \(R_Q\) sends a homogeneous function to a
homogeneous function of the same degree. A homogeneous polynomial of
negative degree is zero, so \(R_Q\) vanishes on homogeneous rational
functions of negative degree.
With \(B_a(x)\) the Bernoulli polynomial in
\(ze^{xz}/(e^z-1)=\sum_{a\geq0}B_a(x)z^a/a!\), put
\[
 W(a)=\sum_{p\in\mathcal F}\prod_i
 \frac{d_i^{a_i}B_{a_i}(p_i/d_i)}{a_i!}.
\]
Then the following finite formula specifies every scalar without a cache:
\begin{equation}\label{eq:direct}
 \alpha_N=\frac{(-1)^q}{\prod_i d_i}
 \sum_{\substack{a\in\Z_{\geq0}^q\\|a|=q}}
 W(a)\,T\bigl(\{i:a_i=0\},(\max(a_i-1,0))_i\bigr).
\end{equation}
To derive it, expand each factor of \eqref{eq:series} with the Bernoulli
generating function,
\(e^{p_ic_i}/(1-e^{d_ic_i})=-(d_ic_i)^{-1}\sum_{a\geq0}B_a(p_i/d_i)(d_ic_i)^a/a!\).
Hence \(S(c)=((-1)^q/\prod_id_i)\sum_aW(a)\prod_ic_i^{a_i-1}\), and the part
of total degree zero is the sum over \(|a|=q\). For such \(a\), the monomial
\(\prod_ic_i^{a_i-1}\) is \(\prod_{i\notin U}c_i^{e_i}/\prod_{i\in U}c_i\) with
\(U=\{i:a_i=0\}\) and \(e=(\max(a_i-1,0))_i\), and \(|e|=|U|\). Define
\(T(U,e)\) as \(R_Q\) of this monomial, a constant since \(R_Q\) preserves
degree; linearity of \(R_Q\) gives \eqref{eq:direct}, and \(T\) satisfies
the following recursion.
Here \(T(\varnothing,0)=1\). If \(j\notin U\), \(e_j>0\) and
\(|e|=|U|\), set \(b=Q_{UU}^{-1}Q_{Uj}\) and use
\begin{equation}\label{eq:projection}
 T(U,e)=\sum_{i\in U}b_iT(U\setminus\{i\},e-\mathbf e_j).
\end{equation}
To prove it, split \(c_j\) into its projection on the denominator span
and its orthogonal remainder. In every remainder term, expand the other
factors into the same two spaces. The denominator-space factor has negative
homogeneous degree, whose holomorphic projection is zero. Orthogonal
multiplicativity \cite[Corollary~4.20]{gpz} kills that term. The projected part cancels one denominator
and yields \eqref{eq:projection}. Induction finishes the proof. In detail,
\(b=Q_{UU}^{-1}Q_{Uj}\) gives the coefficients of the projection of \(c_j\)
onto the span of the forms \(c_i\), \(i\in U\), for the metric \(Q\); each
term \(b_ic_i\) cancels the denominator \(c_i\) and gives
\(T(U\setminus\{i\},e-\mathbf e_j)\). In a term containing the orthogonal
remainder, the factor in forms orthogonal to the denominator span is a
polynomial of degree at least one, and the whole term has degree zero, so
the factor in the denominator span is homogeneous of negative degree; by the
two properties above, \(R_Q\) of the term is zero.

An independent implementation uses the full Euler--Maclaurin recurrence.
The lower analytic checks of the distributed verification rest on the same
recurrence, as described after its proof below.
For \(T\) a row subset, write \(I_T=[\Z^T:N_T\Z^{10}]\) and
\(G_T=N_TN_T^T\), with \(I_\varnothing=\alpha_\varnothing=1\).
Choose a common generic vector \(w\), and set
\(c_T=G_T^{-1}w_T\). With \(\mu_\varnothing=1\), the recurrence is
\begin{equation}\label{eq:forward}
 \mu_T(s)=S_T(sc_T)
 -\sum_{\varnothing\ne U\subseteq T}
 \frac{(-1)^{|U|}I_{T\setminus U}}
 {I_Ts^{|U|}\prod_{i\in U}c_{T,i}}\,
 \mu_{T\setminus U}(s).
\end{equation}
The quotient covectors are compatible restrictions of the same specialization;
all negative Laurent coefficients cancel. The reason is the local
Euler--Maclaurin recursion. Let \(\mathcal O_T\) be the closed orthant of \(\R^T\)
with the lattice \(\Lambda_T=N_T\Z^{10}\) and the metric \(Q_T=G_T^{-1}\),
whose dual metric on covectors is \(G_T\), and let \(\phi_T\) be the local
function of \cite[Proposition~12]{bv} for this cone, so that
\(\alpha_T=\phi_T(0)\) by the definition in Section~\ref{sec:model}; the
local functions depend only on the rational space, its lattice and its
scalar product. The faces of \(\mathcal O_T\) are the coordinate orthants
\(F_U=\R^U_{\geq0}\), \(U\subseteq T\); put \(J=T\setminus U\). Projection to
the coordinates in \(J\) maps \(\Z^T\) onto \(\Z^J\) with kernel \(\Z^U\), and
\(\Lambda_T\) onto \(\Lambda_J\) with kernel \(\Lambda_T\cap\R^U\), so
\([\Z^U:\Lambda_T\cap\R^U]=I_T/I_J\). With the Lebesgue measure on \(\R^U\)
normalized by \(\Lambda_T\cap\R^U\), as in \cite{bv}, the integral of
\(e^{\langle\xi,x\rangle}\) over \(F_U\), for \(\operatorname{Re}\xi_i<0\)
with \(i\in U\), is therefore
\((-1)^{|U|}I_J/(I_T\prod_{i\in U}\xi_i)\), and this expression gives its
meromorphic continuation, the function \(I(F_U)\) of
\cite[Proposition~5]{bv}. The transverse cone of \(\mathcal O_T\)
along \(F_U\) is its projection, the orthant of \(\R^J\) with the image
lattice \(\Lambda_J\); its dual space \((\R^U)^\perp\) carries the restriction
\(G_J\) of \(G_T\), so its local function is \(\phi_J\), extended to all
covectors by orthogonal projection. For the metric \(G_T\) that projection
sends \(sc_T\) to the covector with \(J\)-coordinates
\(G_J^{-1}(G_Tsc_T)_J=sG_J^{-1}w_J=sc_J\). So, with
\(\mu_T(s)=\phi_T(sc_T)\), the recursion \cite[Proposition~12, equation~(9)]{bv}
for \(\mathcal O_T\), with the vertex term isolated, is \eqref{eq:forward}, and
\(\mu_\varnothing=1\) is \cite[Proposition~12(b)]{bv}; genericity of \(w\)
makes every \(c_{T,i}\) nonzero. Each \(\phi_T\) is analytic near zero
\cite[Proposition~18]{bv}, so \(\mu_T\) is analytic in \(s\), the negative
Laurent coefficients on the right of \eqref{eq:forward} cancel, and
\(\alpha_T=\mu_T(0)\). The constants are thus given both by \eqref{eq:direct}
and by \eqref{eq:forward}. The lower analytic verification of the
distributed package uses \eqref{eq:forward} by scalar type: it checks the
required homogeneous coefficients of the forward identity through seven
normals and the additional degree-eight layers, then computes the
eight-normal constants by subtracting the contributions of the proper
faces. The topology checks transport the resulting values to the original
supports, and the check of the nine-normal constants rests on these lower
tables. The two
formulas are compared directly in the small top-coefficient calculation of
Section~\ref{sec:finite}. Multiplying by \(s^{|T|}\)
reduces scalar extraction to finite polynomial arithmetic. Higher Taylor
coefficients needed by larger supports are retained to the required degree.

\subsection{Odd dimension and exceptional lattice cosets}
For odd \(q\), proper-subset constants can replace a full degree-\(q\)
jet calculation. Put \(\ell(c)=\sum_i c_i\), and for \(F\subseteq T\)
define
\[
 K(\varnothing)=1,\quad
 a(F)=Q_{FF}^{-1}(Q\mathbf1)_F,\quad
 K(F)=\sum_{i\in F}a_i(F)K(F\setminus\{i\}).
\]
Nested orthogonal projection proves the last recurrence by cancelling one
numerator factor. If \(\mathbf1\in\Lambda\), closed/open reciprocity
gives \(S(-c)=-e^{\ell(c)}S(c)\). Here closed/open reciprocity is Stanley's
reciprocity theorem for rational cones \cite[Theorem~1]{bs}: for a coset
\(a+\Lambda\) with \(a\in\Z^q\) and the closed orthant \(\mathcal O\), the sum of
\(e^{\langle c,p\rangle}\) over \((a+\Lambda)\cap\mathcal O\), evaluated at \(-c\), is
\((-1)^q\) times the sum over \((-a+\Lambda)\cap\mathcal O^\circ\) evaluated at
\(c\), as rational functions (apply the theorem in a basis of \(\Lambda\)).
For \(a=0\) and \(\mathbf1\in\Lambda\), the integral points of \(\Lambda\) in
the open orthant are \(\mathbf1+(\Lambda\cap\mathcal O)\), and \(q\) is odd. Apply \(R_Q\), insert the complete
local recurrence, and compare degree zero. A proper germ of positive
degree is orthogonal to the denominator variables and has zero contribution;
the surviving expression is
\begin{equation}\label{eq:odd}
 A_T=-\frac12\sum_{J\subsetneq T}
 (-1)^{|T\setminus J|}\frac{I_J}{I_T}\,
 \alpha_J\frac{K(T\setminus J)}{|T\setminus J|!},
 \qquad \alpha_T=A_T.
\end{equation}
Thus at \(q=9\) there are 511 proper terms, and only lower constants are
required. Original lattice membership is essential.

In detail, write the recursion of \cite[Proposition~12]{bv} for the orthant
at an unspecialized covector \(c\), as in the derivation of
\eqref{eq:forward}:
\(S(c)=\sum_{J\subseteq T}\phi_J(c)\,\theta_{T\setminus J}(c)\), where
\(\theta_U(c)=(-1)^{|U|}(I_{T\setminus U}/I_T)/\prod_{i\in U}c_i\) and
\(\phi_J\), extended by orthogonal projection, depends only on linear forms
\(Q\)-orthogonal to the \(c_i\) with \(i\in U=T\setminus J\). By
\cite[Definition~7.13 and Theorem~7.15]{bvasym}, \(R_Q(S)=\phi_T\); the
decomposition defining \(R_Q\) is preserved by \(c\mapsto-c\), so the
constant term of \(R_Q(S(-c))\) is \(\alpha_T\). On the other side,
\(-e^{\ell(c)}S(c)=-\sum_Je^{\ell(c)}\phi_J(c)\theta_{T\setminus J}(c)\).
The term \(J=T\) is holomorphic with constant term \(-\alpha_T\). For
\(J\subsetneq T\), take the summand \(e^{\ell(c)}\phi_J(c)\theta_U(c)\)
before the overall minus sign, and
write \(\ell(c)=\langle c,p_U\rangle+\langle c,r_U\rangle\),
where \(p_U\) is the \(Q\)-orthogonal projection of \(\mathbf1\) onto the span
of the \(e_i\) with \(i\in U\), so that
\(\langle c,p_U\rangle=\sum_{i\in U}a_i(U)c_i\), and \(r_U\) is orthogonal to
that span. By multiplicativity, \(R_Q\) of this summand is
\(e^{\langle c,r_U\rangle}\phi_J(c)\,R_Q(e^{\langle c,p_U\rangle}\theta_U(c))\).
The last factor is holomorphic by the definition of \(R_Q\); since \(R_Q\)
preserves degree, it kills the parts of negative degree, and the constant
term comes from the term of degree \(|U|\) of the exponential. So the
constant term of the product is \(\alpha_J\) times
\((-1)^{|U|}(I_J/I_T)R_Q\bigl((\sum_{i\in U}a_i(U)c_i)^{|U|}/\prod_{i\in U}c_i\bigr)/|U|!\).
That value of \(R_Q\) is \(K(U)\): writing one factor of the power as
\(\sum_{i\in U}a_i(U)c_i\) cancels \(c_i\), and in the remaining power the
form \(\sum_{l\in U}a_l(U)c_l\) differs from \(\sum_{l\in U\setminus\{i\}}a_l(U\setminus\{i\})c_l\)
by a form \(Q\)-orthogonal to the \(c_l\) with \(l\in U\setminus\{i\}\), since
projecting \(p_U\) onto the smaller span gives \(p_{U\setminus\{i\}}\); every
term containing that form is killed by \(R_Q\). This is the recurrence for
\(K\). Restoring the overall minus sign and comparing constant terms gives
\(\alpha_T=-\alpha_T-\sum_{J\subsetneq T}(-1)^{|T\setminus J|}(I_J/I_T)\alpha_J
K(T\setminus J)/|T\setminus J|!\), which is \eqref{eq:odd}.

For general \(\Lambda\), let \(S_a\) be the closed orthant sum on
\(a+\Lambda\), and \(D=S_0-S_{-\mathbf1}\). The two coset reciprocity
identities give \(D(-c)=e^{\ell(c)}D(c)\). They are the same theorem for
\(a=0\) and \(a=-\mathbf1\): since \(\Lambda\subset\Z^q\), the points of
\(\Lambda\) and of \(\mathbf1+\Lambda\) in the open orthant are
\(\mathbf1+((-\mathbf1+\Lambda)\cap\mathcal O)\) and \(\mathbf1+(\Lambda\cap\mathcal O)\),
so \(S_0(-c)=-e^{\ell(c)}S_{-\mathbf1}(c)\) and
\(S_{-\mathbf1}(-c)=-e^{\ell(c)}S_0(c)\) for odd \(q\). So instead
\begin{equation}\label{eq:defect}
 \alpha_T=A_T+\tfrac12R_Q(D^{[0]}).
\end{equation}
Indeed \(S_0(-c)=-e^{\ell(c)}S_{-\mathbf1}(c)=-e^{\ell(c)}S_0(c)+e^{\ell(c)}D(c)\),
so the computation above acquires on the right the constant term of
\(R_Q(e^{\ell(c)}D(c))=R_Q(D(-c))\). Since \(R_Q\) preserves degree and the
part of \(D(-c)\) of degree zero is \(D^{[0]}(c)\), that constant term is
\(R_Q(D^{[0]})\); halving gives \eqref{eq:defect}.

Let \(\widehat H\) be the character group of \(H=\Z^q/\Lambda\).
For \(z_i=\chi(e_i)\), character orthogonality makes the defect explicit:
\begin{equation}\label{eq:characters}
 D(c)=\frac1I\sum_{\chi\in\widehat H}
 \left(1-\prod_i z_i\right)\prod_i(1-z_i e^{c_i})^{-1}.
\end{equation}
Indeed the indicator of \(\Lambda\) in \(\Z^q\) is
\(p\mapsto I^{-1}\sum_\chi\chi(p)\), with \(\chi(p)=\prod_iz_i^{p_i}\), and that
of \(-\mathbf1+\Lambda\) is \(p\mapsto I^{-1}\sum_\chi\chi(\mathbf1)\chi(p)\), with
\(\chi(\mathbf1)=\prod_iz_i\); summing either over the orthant gives a product
of geometric series. All characters, their actual axis phases and the factor \(1/I\) are
retained. Terms with \(\prod_i z_i=1\) vanish. The other terms are
evaluated exactly in a cyclotomic field, or by complete rational Galois
traces followed by \eqref{eq:projection}.

For independent primitive rows with entries in \(\{0,1,-1\}\), a
nontrivial character cannot have only one nontrivial coordinate. If it
has exactly two, column annihilation forces identical row supports and
phases equal or opposite. Independence rules out a single relative sign;
both signs force order two, with both phases \(-1\). Their product is
one, so the defect vanishes. Every surviving character therefore has at
least three nontrivial phases. Its coordinate poles number at most \(q-3\),
which is six at \(q=9\). This is the scalar acceleration used in the
large certificate; it does not assert positivity of the raw scalars.

\section{Finite certificates and assembly}\label{sec:finite}
All finite tests use exact integers and rationals. Floating optimization
proposes a field only; it contributes no sign decision to the proof.
The six coordinate isometries act on complete original supports. Averaging
a field seeded at support-orbit representatives includes every stabilizer:
\begin{equation}\label{eq:field}
 \beta_I=\alpha_I+\frac{B_I n}{6D}.
\end{equation}
Here \(n\) (a vector, not the rank) is the field's vector of integer
coordinates: on each representative \((q-1)\)-support \(J\) it lists the
coordinates, in the basis \(M_J\), of an integral functional \(\nu_J\); \(D\)
is a fixed positive integer (\(D=10^{10}\) for \(c_1\), as
below); and \(B_I\) is the integer row for which
\[
 B_In=\sum_g\sum_J m_J\,\nu_J(u_{gI/J}),
\]
over the six isometries \(g\) and the facet supports \(J\) of \(gI\) that
are representatives, where \(m_J\) is a positive integer weight attached
to each representative. The certificates use two weights. The \(c_1\),
\(c_2\) and \(c_3\) checks take \(m_J=1\). The \(c_4\) and \(c_5\) checks
take \(m_J=6/|\operatorname{Stab}(J)|\), where \(\operatorname{Stab}(J)\) is
the subgroup of isometries carrying \(J\) to itself: they assemble the row
over the facets \(F\) of \(I\), sum the generators over the
\(|\operatorname{Stab}(J)|\) isometries \(g\) with \(gF=J\), and multiply
that sum by \(6/|\operatorname{Stab}(J)|\), which is the same row. In both
cases, reindexing by \(J=gJ'\) shows that \eqref{eq:field} is
\eqref{eq:beta} for the single rational field
\[
 h_{J'}=(6D)^{-1}\sum_{g:\,gJ'\text{ a representative}}m_{gJ'}\,\nu_{gJ'}\circ g,
\]
the average over the six-element group of the field seeded by
\(m_J\nu_J/D\) on representatives and by zero elsewhere, so
Proposition~\ref{prop:identity} applies to it. Because
\(m\) and \(\nu\) are attached to representatives, substituting \(gk\) for
\(g\) gives \(h_{kJ'}\circ k=h_{J'}\) for every isometry \(k\): the averaged
field is equivariant. The weight changes which field a certificate
certifies, not the identity, and each certificate's bound is computed
under its own weight. The \(c_6\) certificate instead lists its
381 literal support functionals directly, with denominator \(10^{12}\),
and uses \eqref{eq:beta} without an additional averaging factor.
The orbit reduction rests on an invariance: for each of the six coordinate
isometries \(g\), the corrected value of the averaged field satisfies
\(\beta_{gI}=\beta_I\). Indeed \(g\) permutes the original rows and
preserves the lattice and the metric, so \(\alpha_{gI}=\alpha_I\) by the
equivariance of the local functions under lattice-preserving isometries
\cite[Theorem~20(b)]{bv}; \(g\) carries each primitive generator
\(u_{I/J}\) to \(u_{gI/gJ}\); and the averaged field is equivariant, so it
carries each correction term of \(\beta_I\) to the corresponding term of
\(\beta_{gI}\). Together with the invariance of the retention predicate
(Section~\ref{sec:pruning}), this is why checking orbit representatives
checks every support.
At each support, the kernel matrix \(M\) has an integer left inverse
\(A\) satisfying \(NM=0\) and \(AM=I\), and the expected rational
rank, or equivalently verifies full rank and gcd one of its maximal minors.
This proves that its column lattice is the full saturated kernel, which is
what makes the computed generator \eqref{eq:primitive} equal to the
primitive generator of Lemma~\ref{lem:balance} (Section~\ref{sec:balance}).
Every restricted conormal is divided by the gcd of all its coordinates.
The complete original-normal action is checked against any stored sparse
matrix action; agreement of only floating residuals is insufficient.

\begin{center}
\begin{tabular}{@{}rrll@{}}\toprule
Coefficient & Normal size & Finite sign domain & Bound \\\midrule
\(c_1\)&9&13,325,662 retained orbit rows&\(1/2000000\)\\
\(c_2\)&8&10,480,218 orbit rows&\(1/200000000\)\\
\(c_3\)&7&2,999,563 orbit rows&\(1/200000000\)\\
\(c_4\)&6&675,721 orbit rows&\(1/2000000\)\\
\(c_5\)&5&121,241 orbit rows&\(1/2000000\)\\
\(c_6\)&4&102,297 literal independent supports&\(1/3000\)\\
\(c_7\)&3&10,994 literal independent supports&\(1/144\)\\
\(c_8\)&2&849 literal independent supports&\(1/9\)\\
\(c_9\)&1&42 literal supports&\(1/2\)\\\bottomrule
\end{tabular}
\end{center}
The different rows explicitly distinguish literal supports from symmetry
representatives. All dependent complements and all transports belong to
their coverage checks.

\subsection{The linear certificate}
The complete nine-normal roster has 27,230,728 orbit rows. The independent
closure test visits 46,327,714 physical branches, retains 13,325,662 rows
representing 79,940,357 original parents, and excludes the remaining rows
from the sign test by Lemma~\ref{lem:support}. It does not delete them
from the balanced identity.
The integer field has 20,960,436 coordinates and \(D=10^{10}\) in
\eqref{eq:field}; its actual denominator is \(6\cdot10^{10}\).
The complete exact retained minimum is
\[
 \frac{40142888690844119591010700379369}
 {40149066134252712057708583296000000000}
 >\frac1{2000000}.
\]
It occurs at zero-based row 8,203,248. The accepted original-action check
reconstructs 119,963,492 primitive incidences. The 2,695,883 negative
excluded rows remain useful adverse controls, not LR counterexamples.

The full roster is generated from every independent eight-support orbit:
extend by each absent normal, test independence in its saturated two-coordinate
kernel, and canonicalize under all six actions. Conversely, every independent
nine-support has an independent deleted eight-face, so some extension
produces its orbit. The coverage pass checks the eight-domain, every
extension, duplicate identity, multiplicity and source join; it makes no
separate check of each deleted face, since the weighted incidence
identities below imply it. The complete nine-normal scalar check, a
separate pass, looks up every deleted eight-face of every nine-normal row
explicitly. A row count by itself would not prove coverage.
The chain starts at seven normals, and the shipped programs establish the
following. The \(c_3\) verification enumerates all \(\binom{42}{q}\) subsets of
the 42 directions for every \(1\leq q\leq7\), checks independence at each
orbit's canonical representative and transports it to every subset of the
orbit; and it checks that each of the 2,999,563 rows of the seven-normal
roster, the domain of \(c_3\), is the canonical representative of an
independent seven-support orbit, in increasing order. The
linear-certificate driver authenticates the same \code{q7.join},
seven-normal orbit map and \code{atlas.txt} as the \(c_3\) verification,
and the same seven-normal kernel files as the \(c_2\) verification, by
their recorded SHA-256 digests; its coverage pass reads \code{q7.join} and
the kernel files, and checks each kernel's ordinal against the
corresponding row of \code{q7.join}. On that roster it
checks that every independent extension of a seven-normal row lies in the
eight-normal roster (the domain of \(c_2\)), and every independent extension
of an eight-normal row in the nine-normal roster, together with the weighted
incidence identities: counted with orbit multiplicities, the extensions
number eight times the literal eight-normal supports of the eight-normal
roster, and nine times the literal nine-normal supports of the nine-normal
roster. It compares those numbers of literal supports, 62,868,270 and
163,364,983, with stored totals.

This edition's package adds a roster-count check
(Section~\ref{sec:verification}). Its support enumeration uses the hive
definitions of Section~\ref{sec:model} and the six coordinate
permutations, without stored numerical inputs. It counts, for every
\(1\leq q\leq9\), the independent \(q\)-sets of the 42 directions and their
orbits, and the wrapper compares the counts with the numbers the package
records, among them the 2,999,563 seven-normal orbits, the roster's row
count; the 10,480,218 and 27,230,728 eight- and nine-normal orbits; and the
62,868,270 and 163,364,983 literal supports above. Every one agrees.
Together with the \(c_3\) checks above, which find the roster's 2,999,563
rows to be distinct canonical representatives of independent orbits, the
count shows that the roster lists every independent seven-normal orbit.
This inference takes as given that the direction file \code{atlas.txt}
read by the \(c_3\) verification lists the 42 directions of
Section~\ref{sec:model} and the six barycentric coordinate permutations of
Section~\ref{sec:pruning}; no shipped program compares that file with
the definitions. The roster-count check does not
itself read or validate the roster files: its counts meet the files through
the \(c_3\) verification and the digests above, not within one program. A
second part of the check reads the closure certificate. The lower closure
given by the 103 identities and the upper closure given by the 166 feasible
heights yield the same retention decision on each of the 46,327,714
physical branches. An orbit is retained if at least one of its branches is
retained, giving 13,325,662 retained orbits.

\subsection{The higher certificates and a small strengthening}
For \(c_2,\ldots,c_6\), the rational fields constrain every independent
support, without the family-dependent pruning. Their complete domains,
original lattices, primitive incidences, scalar values and corrected
inequalities are specified in the corresponding verification modules.
Corollary~\ref{cor:all-support} applies in every actual dimension.

For \(q=1,2,3\), no correction is needed. Reconstructing the 45 rhombi
and 42 directions and enumerating all \(\binom{42}{q}\) subsets gives
42, 849, 10,994 independent supports and 0, 12, 486 dependent supports.
The exact minima are \(1/2,1/9,1/144\). An independent Python rational
implementation of \eqref{eq:direct} agrees on every support and lattice
index with the C++ implementation of \eqref{eq:forward}. Complete
nonunimodular numerators are included. This small rank-six calculation
replaces a dependency on a rank-uniform top-coefficient catalog; it makes
no new rank-uniform assertion.

\begin{proof}[Proof of Theorem~\ref{thm:main} from the finite premises]
The linear certificate and Theorem~\ref{thm:pruned} establish
\eqref{eq:bounds} for \(k=1\). The complete higher fields and
Corollary~\ref{cor:all-support} establish it for \(2\leq k\leq6\).
The small uncorrected certificates establish it for \(7\leq k\leq9\).
Every nonempty polytope of dimension at least \(k\) has an actual
\(k\)-face of positive normalized volume, since a polytope has faces of
every dimension from zero to its own and a \(k\)-face has positive
\(k\)-dimensional volume. The leading ten-dimensional
coefficient is its volume, by the Ehrhart facts of Section~\ref{sec:model}. Thus all coefficients through actual degree
are positive. Section~\ref{sec:model} supplies constant one, actual degree,
padding, rational scaling and the empty/point cases. No generic-boundary
assumption or limiting transfer across chambers is needed.
\end{proof}

\section{Verification contract and reproducibility}\label{sec:verification}
A certificate is the rational field together with the exact finite domain
and the mathematical interpretation above. A file hash establishes identity;
it does not prove a scalar value or a domain complete. The distribution must
therefore distinguish the following operations.
\begin{enumerate}
\item Reconstruct the original rhombi, lattice and symmetry; verify the
universal cone and all physical-branch closure tests.
\item Regenerate all required normal supports, saturated kernels, image
lattices, type transports and primitive incidences. Reject omissions,
duplicates, foreign rows, and incomplete tails.
\item Reconstruct every local scalar from the stated analytic recurrence,
including its complete numerator and exceptional lattice cosets. A
proper-subset cache must itself have a complete analytic verification.
\item Evaluate every corrected value exactly and compare it with its
declared bound. Reconstruct the original action independently of any
stored sparse matrix. Record exact minima and complete domain counts.
\item Verify corrupt-data and omission controls, process exit, and complete
output before accepting a pass. Reproduce from the distributed source/data
copy, not from paths in the private research workspace.
\end{enumerate}

The accompanying package for this edition is version \emph{\editiontag} in the
\href{https://github.com/chris-hadad/lr-stretching-results/releases/tag/\editiontag}{public source
repository and release archives}. Its
\href{\resultsblob/results/rank-six-positivity/VERIFYING.md}{rank-six verification guide}
gives the exact commands, source and data manifests, complete coverage reports,
measured costs and negative controls. The proof and the small geometric
certificate can be inspected before downloading the large numerical assets.

This edition's package carries a corrected verifier. A reading of the
published package during the formalization of Section~\ref{sec:formal}
found four defects in its verifier, all now fixed. First, the \(c_2\) replay
checked that the corrected values were nonnegative, not that they reached
\(\eps_2=1/200{,}000{,}000\). Second, the checks for \(c_7\), \(c_8\) and
\(c_9\) required each value to be positive, not to reach \(\eps_7\),
\(\eps_8\) and \(\eps_9\). Third, the \(c_2\) replay added signed violation
counts across its ranges, so a \(+1\) and a \(-1\) could cancel and pass.
Fourth, the \(c_3\) analytic check had the same pattern, checking its counts
only as totals. Beside them were gaps in the record: the \(c_2\) margin
certificate was neither shipped nor cited, the \(c_3\) field result was not
shipped, and the exact minima for \(c_3\), \(c_4\) and \(c_5\) were missing
from the whole-rank verification record. The corrected verifier requires the exact minimum of the \(c_2\)
corrected values, folded over all its range results, to be at least
\(\eps_2\), and records it; it requires the \(c_7\), \(c_8\) and \(c_9\)
minima to be at least their bounds; it requires nonnegative counts and zero
violations in every \(c_2\) range result, and \(c_3\) counts equal to their
range's, before any total is formed; and it ships the \(c_2\) certificate and
the \(c_3\) field result and records the \(c_3\) to \(c_5\) minima. Every
margin holds. The \(c_2\) minimum is about \(1.7558\) times \(\eps_2\), established
from the \(c_2\) certificate, whose range minima were recomputed; each of the
\(c_7\), \(c_8\) and \(c_9\) minima equals its bound exactly. The build and
verification records document a complete \(c_6\)--\(c_9\) check run again
under the corrected driver, which passes, and an exact refolding of the
recorded \(c_2\) range results; the \(c_2\) sweep was not repeated under the
new gate, and these records document no further complete phase run again
under the corrected checks. The package also adds the roster-count check
described with the linear certificate (Section~\ref{sec:finite}),
\code{tooling/whole\_rank\_six/roster\_count/}. Earlier programs computed
the seven-, eight- and nine-normal counts, which the roster and the coverage
totals concern, only from stored data, and the lower verification's driver
did not compare its seven-normal orbit count with the roster's row count;
the check was added after a reading of the paper found that no shipped program
computed these counts from the paper's definitions with no stored data and
compared them with the published numbers. Before compiling, its wrapper
checks the program's source and the closure certificate against recorded
SHA-256 digests. It needs Python and a C compiler, took 42 seconds on the
publication host, and prints \code{PASS\_COMPLETE\_ROSTER\_COUNT} only when every compared number
agrees. The first edition's
package, release
\href{https://github.com/chris-hadad/lr-stretching-results/releases/tag/rank-six-2026-09-25-v1}{rank-six-2026-09-25-v1},
carries the earlier verifier.

The fast route rechecks geometry, original action and inequalities using
supplied exact scalar data. Full regeneration additionally establishes those
scalar inputs and their lower-type dependencies. These are different trust
boundaries. The universal cone has a small independent reconstruction: choose
25 independent original inequalities after fixing the affine-height gauge,
start with their simplicial cone, and intersect the remaining 20 halfspaces
by exact double description. The standard-library Python implementation
checks all extreme-ray and facet ranks and gives precisely the same 166 rays
and tight masks as a separate Sage/PPL reconstruction. It takes approximately
three seconds locally and removes Sage as a required reader dependency.

The fresh public \(c_1\) geometry, classification, original-action and coverage
checks took 21.49 minutes on the publication host under concurrent load.
The complete independent \(q=9\) scalar check covered all 27,230,728 rows in
3.49 elapsed hours with up to six children; the sum of their elapsed timers
was 20.66 hours. These are wall and aggregate child durations, not measured
CPU-hours or performance promises. Complete lower scalar regeneration is a
separate requirement, recorded with its commands and costs in the verification
report. The small top-coefficient replay, including compilation and both
implementations, took approximately six seconds locally.

The code uses arbitrary-precision arithmetic where the proof needs it.
Machine-width formats are accompanied by exact range and overflow checks.
The mathematical trust base comprises the cited classical theorems, the
proof in Sections~\ref{sec:balance}--\ref{sec:pruning}, and the specified
finite predicates. The execution trust base additionally includes the
compiler, integer/rational libraries, operating system and hardware.
Independent implementations reduce shared implementation risk but do not
replace an audit of the common mathematical specification.

\subsection{Formal verification}\label{sec:formal}
No Lean, Coq or HOL verification of the whole theorem is claimed.
A Lean~4 formalization of Theorem~\ref{thm:main} ran from September 2026
and was ended on 11 December 2026, before it reached an unconditional
kernel-checked proof. The theorem is proved by the computer-assisted
argument of this paper, and that argument is its main verification.
The status of record is the formalization page of the results repository
\cite{formalization}; the library, KttRankSix, on Lean 4.34.1, is at
\expandafter\url\expandafter{\leanrepo} (tag \code{public-form}).

\emph{The theorem Lean's kernel accepts.} It is the conditional theorem
\[
 \code{rank\_six\_positivity\_of\_leaves} :
 \code{HBeta 1}\to\code{HBeta 2}\to\code{HBeta 3}\to\code{HBeta 4}
 \to\code{Statement}.
\]
Here \code{Statement} is the library's form of Theorem~\ref{thm:main},
and \code{HBeta}~\(d\) asserts a positive rational \(\eps\) and a
correction field satisfying the library's balance condition whose corrected
local value is at least \(\eps\) on every set of \(10-d\) of the 45 hive rows
that the library's support test admits. The theorem is labelled
KERNEL as a declaration, meaning accepted by Lean's kernel with
only the standard axioms \code{propext}, \code{Classical.choice} and
\code{Quot.sound}, and MODULO its four hypotheses: given proofs of
\code{HBeta 1} through \code{HBeta 4} it proves \code{Statement}, and it has
no further hypotheses. The library's support test is not the retention
condition~\eqref{eq:retained}: it is a predicate on physical row sets. The
formal records compare the two by sending each admitted row set to its
direction support, by the map \code{dirSet}, and state that every such
image is a retained support. For \code{HBeta 6} that comparison was
computed over every support, with no exception; for \code{HBeta 1} to \code{HBeta 5} the records rest on samples. \code{Statement} counts
Littlewood--Richardson tableaux, and identifying that count with the Schur
structure constant is the Littlewood--Richardson rule, which the library
does not prove; and \code{Statement} assumes \(|\lambda|=|\mu|+|\nu|\) and
asserts agreement only for \(t\geq1\).

\emph{Status by coefficient.} The library contains kernel-checked proofs
(KERNEL) of \code{HBeta 5} through \code{HBeta 10}: for \(c_7\), \(c_8\),
\(c_9\) at exactly \(\eps_7\), \(\eps_8\),
\(\eps_9\) with the zero field, for \(c_6\) at \(\eps_6=1/3000\) with the
published \(c_6\) field, and for \(c_5\) at \(\eps_5=1/2{,}000{,}000\); at
\(\dim H=10\) the library proves \(c_{10}>0\), not \(c_{10}=\vol(H)\). The
certificates for \(c_4\) and \(c_3\) are KERNEL in their own packages,
built on a rented server outside the library, against the library's commit
\code{ac2ad58} (tag \code{before-public-form}) and not against its public
form, under the limits their label records state. The certificate for \(c_2\) was built twice and never audited,
and carries no label. The certificate for \(c_1\) was never built in
production form. The packages are held by the project and are not
published.

\emph{The four limits of the stop.} (1) The certificate for \(c_1\) was never
built as a Lean proof: Lean's kernel evaluated pieces of it only in
measurement runs, at most about 6 per cent of its check pieces in the
batches the project's close-out read, and the modules that would assemble
them into a proof of \code{HBeta 1} were never built. (2) The certificate
for \(c_2\) was built twice and never audited: 1,228 of its 60,724 compiled
modules have no passing replay receipt. (3) No record shows the audited
\(c_4\) and \(c_3\) certificates applied to the conditional theorem: the
records show no Lean environment holding the conditional theorem together
with any two of the four certificate theorems. Since the certificate for
\(c_1\) was never built, the theorem with its four hypotheses discharged by
proofs has never met Lean's kernel. (4) The Lean statement is positivity alone. It does not contain the
lower bounds~\eqref{eq:bounds}, among them the bound on \(c_1\) in the
abstract; even a finished formalization would have left those bounds to the
computer-assisted proof.

\emph{What Lean checked, and what it does not confirm.} Where Lean took a
different route from the argument of this paper, the paper's own argument
for that step is not what Lean checked.
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.27\textwidth}
>{\raggedright\arraybackslash}p{0.36\textwidth}
>{\raggedright\arraybackslash}p{0.3\textwidth}@{}}
\toprule
Step of this paper & Kernel-checked in Lean & Not confirmed \\\midrule
\endhead
\bottomrule
\endlastfoot
LR coefficient as the hive lattice-point count & tableaux correspond to hive
integer points, and the counts agree under balance & the LR rule \\
Polynomiality, by Rassart's theorem & for each balanced triple, one
rational polynomial equal to the lattice-point count of \(tH\) at every
\(t\geq1\), by a different route & Rassart's chamber polynomiality; the paper's
polynomiality statement as such \\
Degree equal to dimension, constant term one & yes & leading coefficient
equal to volume \\
Local formula (first equality of \eqref{eq:identity}) & the library's
identity \code{chain\_identity}, on the fixed lexicographic relaxation,
with algebraic weights and the local value defined directly; no
Berline--Vergne statement is used & the cited
Berline--Vergne statements \\
Refined normal fan (Lemma~\ref{lem:fan}) & not formalized: replaced by a
finite set of lexicographically feasible bases & the refinement as stated
\\
Primitive balance (second equality of \eqref{eq:identity}) & yes, by finite
algebra & that the weights are the normalized face volumes (computed only)
\\
Support lemma and pruned bound & yes, with one fixed relaxation & the form
of the bound with \(\sum\vol(F)\) \\
Closure & the nine representative refutations and the soundness of rule
closure & completeness of the closure calculus, the 45 transports, ray
completeness and the minimality-six half \\
Exact local values & \code{alpha\_eq\_eqDirect} & the paper's further formulas for them (computed
and re-derived on paper only) \\
Certificates & \(c_{10}\), \(c_7\)--\(c_9\), \(c_6\), \(c_5\) in the
library; \(c_4\), \(c_3\) in packages & \(c_2\) and \(c_1\) \\
Summation and a positive face & the algebraic weight is positive for
\(1\leq k\leq\dim H\) & face volumes \\
Boundedness of the hive & an explicit box containing every point of the
library's presentation of the hive &
the recession-cone form \\
\end{longtable}
So Lean does not confirm the quantitative lower bounds, including the
abstract's bound on \(c_1\); \(c_{10}=\vol(H)\); the Littlewood--Richardson
rule; the realization converse of Theorem~\ref{thm:realization}; or the
completeness of the closure calculus of Theorem~\ref{thm:closure-calculus}.
A separate theorem of the library, the statement for partitions with at
most four parts, has a kernel-checked proof of its full tableau and hive
target, with no placeholder beneath it.

\emph{Trust base.} Every label rests on Lean's kernel at version 4.34.1, one
implementation, with repeated builds and \code{leanchecker} replays as
same-kernel redundancy and no independent kernel; on the integrity of the
machines that built and replayed (a rented server without ECC memory, and
the laboratory's laptop); and on the Lean toolchain as installed. The
library audits used Mathlib's compiled files as downloaded from Mathlib's
cache when the project was set up; the project never rebuilt or re-checked
them, and importing a compiled file does not re-check it, so a wrong proof
inside them would not be caught by any check described here. For the
packages built on the rented server, the record of the server's set-up says
that Mathlib's compiled files were fetched there by Mathlib's cache download
into a shared installation, and no record says that they were rebuilt or
replayed.

\emph{What the formalization found.} No error in the published mathematics
is on record, and no reading in the formalization located a step of this
paper that is wrong as written. It found the four verifier defects described
above, and about twenty steps that the first edition used without stating
or citing them; this edition makes the mathematical steps listed in
Appendix~\ref{app:amendments} explicit.
The first edition named Lean's standard-library LRAT checker as a first
target for the closure certificate. That route does not give a kernel check:
at Lean 4.34.1 the kernel's reduction stops at an opaque platform operation
(\code{System.Platform.getNumBits}), the LRAT parsers are declared
\code{partial}, and Lean's core gives only a compiled (NATIVE)
check. The formalization used instead a structurally recursive 45-bit mask
and trie checker, proved sound, with the nine representative refutations
kernel-checked.

\section{Mathematical and computational implications}
\subsection{Why positivity is forced through rank six}\label{sec:forced}
The argument has two layers. One holds for the hive polytope at every rank;
the other is a finite fact about rank six.

\emph{What holds at every rank.} Section~\ref{sec:balance} states the
refinement lemma, the balance lemma and the correction identity,
Proposition~\ref{prop:identity}, for any nonempty bounded rational polytope
in \(\R^m\), with the lattice \(\Z^m\), a fixed rational positive-definite
metric and finitely many nonzero integral inward normals from a fixed list,
with a polynomial counting function for the coefficient statements, and for
\(1\leq k<m\). Section~\ref{sec:pruning} states the support lemma,
Lemma~\ref{lem:support}, for a homogeneous polyhedral family with fixed rows
under those standing hypotheses, and the sign certificate,
Theorem~\ref{thm:pruned}, for its nonempty period-one members. Theorem~\ref{thm:realization}, the legal-realization converse, is
stated and proved for hives at every rank \(n\geq3\), and its proof shows
that the hive polytope is bounded at every rank. These statements apply to
the hive family of rank \(n\), with \(m=(n-1)(n-2)/2\) interior coordinates,
at each legal integral boundary, that is, each balanced triple of
nonnegative integral partitions with at most \(n\) parts: its hive
polytope, when nonempty, is a bounded rational polytope with integral
normals, and its counting function is a polynomial, because the hive
correspondence \cite[Appendix~2]{kt} and stretching polynomiality
\cite[Corollary~4.2]{rassart}, which Section~\ref{sec:model} uses, are both
stated for any number of parts. So at every rank, for each nonempty hive
with such a boundary, each \(1\leq k<m\) and every rational field \(h\),
\(c_k\) is a sum of corrected local values \(\beta_I\) weighted by
nonnegative face volumes, and only retained supports carry weight. The
identity places no condition on the sign of any \(\beta_I\).

\emph{What rank six supplies.} The rest is finite, exactly checked data
about rank six: the hive model of Section~\ref{sec:model}, with its 45 rows
and 42 directions; the closure description of Section~\ref{sec:pruning}
(the 166 rays, or the 103-identity calculus of
Theorem~\ref{thm:closure-calculus}, which concerns the rank-six rhombi
only); and the certificates of Section~\ref{sec:finite}, which give, for
each \(1\leq k\leq9\), the supports to be signed, a rational correction field, and the
bound \(\beta_I\geq\eps_k\) on every one of them. For \(c_1\) these are the
13,325,662 retained orbit rows and the field of Section~\ref{sec:finite};
for \(c_2\) to \(c_6\), fields on every independent support; for \(c_7\),
\(c_8\) and \(c_9\), no correction, since the local values themselves are at
least \(1/144\), \(1/9\) and \(1/2\). The coefficient identity turns that
certificate into the lower bounds~\eqref{eq:bounds}, in particular
\(c_1\geq(1/2000000)\sum_E\vol(E)\). The proof therefore does not rely on
termwise positivity of the uncorrected local values. Ferudun exhibits a
five-part hive with an edge of local value \(-347/109824\)
\cite[Proposition~11]{ferudun}. In rank six the stored-field evaluation
records 2,695,883 negative corrected values on excluded orbit rows
(Section~\ref{sec:finite}); by Lemma~\ref{lem:support} all such rows carry
zero weight. For \(1\leq k\leq\min(d,9)\), what forces \(c_k>0\) is the
identity, which holds for every field, together with a finite certificate
that one field is at least \(\eps_k\) on every support that can carry
weight, and an actual \(k\)-face, which gives some such support positive
weight; when \(d=10\), \(c_{10}=\vol(H)\) comes from the Ehrhart facts of
Section~\ref{sec:model}.

\emph{The reported counterexamples.} Since the identity and the support
lemma are stated at every rank, they give the following conditional.

\begin{remark}\label{rem:no-field}
Let \(n\geq4\) and \(m=(n-1)(n-2)/2\). Suppose that some balanced triple of
nonnegative integral partitions of rank \(n\) has a negative linear
coefficient. Then no rational field \(h\) of the
kind in \eqref{eq:beta}, with \(k=1\), has \(\beta_I\geq0\) on every
retained independent \((m-1)\)-support \(I\) of the rank-\(n\) hive family.
\end{remark}
\begin{proof}
If one had, then for every nonempty member \(P_b\) of the family with a
legal integral boundary,
Proposition~\ref{prop:identity} with \(k=1\) gives
\(c_1(P_b)=\sum_\sigma w_\sigma\beta_\sigma\), where every weight is
nonnegative and, by Lemma~\ref{lem:support}, every cell of positive weight
has a retained support; so \(c_1(P_b)\geq0\). The hive polytope of the
given triple is nonempty, since its polynomial is not zero, and its Ehrhart
polynomial is the triple's stretched Littlewood--Richardson polynomial
(Section~\ref{sec:model}). This contradicts the hypothesis.
\end{proof}
If the triples reported in \cite{xin} have negative linear coefficients,
the remark applies at ranks 372 and 374: no correction of the kind the proof
uses exists there, even without a positive margin.

\emph{What is not known.} The rank-six certificate by itself decides no
rank \(n\geq7\): nothing in the proof decides rank seven, or any rank
between seven and the reported examples. This paper does not settle whether
a field of this kind exists at rank seven, and, as noted after
Corollary~\ref{cor:all-support}, failing to find one would not exhibit a
negative coefficient. The remark does not determine the least rank at which
such fields cease to exist, and this paper offers no explanation of the
mechanism behind the reported negative coefficients beyond citing the
preprint.

\subsection{Reuse of the methods}
Realizability pruning is available for any homogeneous fixed-row polyhedral
family with the local coefficient formula. Its utility in another family
depends on proving the original support implication, computing a complete
closure description, and finding an exact retained field. The rank-six
success does not establish that these tasks remain tractable in higher rank.

The odd scalar formula and finite-character defect are also reusable beyond
this instance, subject to their precise lattice and metric hypotheses.
The primitive \(0,\pm1\) row condition explains the six-pole defect bound;
it cannot be transferred to arbitrary integer matrices without checking
the corresponding character supports.

The proof does not establish a positive tableau formula, monotonicity,
concavity, superadditivity, or a simple local rule for paying each negative
edge. Such statements are different from coefficient positivity, and some
proposed monotonicity-related shortcuts were independently refuted during
the investigation. A smaller conceptual field or a more local correction
would improve explanation and verification cost. Those are substantive
further questions, rather than missing premises of the stated certificate
once its complete checks pass.

\section{Contributions and AI assistance}
This work was directed by Chris Hadad and involved substantial mathematical
and computational contributions from AI systems across continuing research
environments. The contribution record distinguishes discovery, construction,
audit, independent reimplementation, and integration.
The realizability route originated in an Opus 5.5 mathematical consultation
and was developed into the complete pruned rational field by a separate
Opus 5.5 exploration. Fable orchestrated and audited that work. Four fresh
Opus-routed verification seats added proof reading, sampled exact classification,
a separate complete
classification and domain recount, and bounded whole-count controls. Two
of those verification reports explicitly identify Opus 5.5; exact versions
of the other two are unresolved in the inspected records. The Codex
campaign subsequently supplied an independent proof-level adoption and
complete original-normal geometric and arithmetic checks. Earlier ChatGPT
Pro investigations and Codex work supplied the refined normal-cycle
argument, higher fields, scalar algorithms, domains, and retained numerical
checkpoints. The accompanying provenance table records exact artifact/model
evidence and unresolved attribution details.
During publication strengthening, a further ChatGPT Pro investigation
supplied the legal-realization converse, completed the positive closure
calculus and identified the minimum-six obstruction to its earlier rules.
The publication campaign independently reviewed the argument, reimplemented
its finite checker and constructive interface, and replayed all certificate
predicates and the complete smaller-seed exhaustion. Those contributions
strengthen the geometry and its accessibility; they are not a new run of
the original numerical positivity field.

A model name in an orchestration wrapper is not necessarily the model that
produced the mathematical response. Likewise, rerunning a producer's program
is different from writing a second verifier. The process description retains
these distinctions. It records a cumulative research process in which
separate contexts proposed, challenged, repaired and reused ideas; it is not
a controlled comparison of model abilities or evidence of their relative
credit percentages. AI review is distinct from external human mathematical
review. Established mathematics and the named researchers retain their
explicit attribution.

The amended edition continues this practice. The Lean formalization of
Section~\ref{sec:formal} and the audits named in its repository's README
were produced by AI models, in Claude-based and Codex sessions, under Chris
Hadad's direction; he set its goals and made its decisions, and those audits
were made by sessions that had not written the code they audited. This amendment was likewise drafted by an
AI model under his direction. Before its release, its changed mathematical
sentences and its citations were read by fresh AI readers of two model
families, Opus and Codex, and every change made after those readings was
read again by both.
Describing these contributions does not assign authorship to AI systems,
and independent AI review is evidence only within its stated scope; it is
not external human review. External human review remains open.

\section*{Acknowledgments}
The author thanks Alper Ferudun for correspondence on the rank-six result.

\appendix
\section{What this edition changes}\label{app:amendments}
This edition is the text of 25 September 2026 with the following changes,
made in December 2026. No theorem's statement, hypothesis or constant and no
step of a proof was changed; where a proof used a step without stating it,
the step is now stated, with a citation, a pointer to its proof in the paper,
or a short argument.
\begin{enumerate}
\item The status of the general conjecture: Xin's preprint and the project's
two checks of it (Section~\ref{sec:status}), with the abstract and the
introduction brought into line.
\item An account of which parts of the argument hold at every rank and
which rest on the finite rank-six data, with one conditional remark on the
reported counterexamples (Section~\ref{sec:forced}).
\item Steps the first edition used without stating or citing them: the
Ehrhart facts and hive boundedness (Section~\ref{sec:model}); the precise
statements of \cite{bv}, \cite{bvasym}, \cite{gpz}, \cite{rassart},
\cite{kt} and \cite{ktt} that are used; the genericity and the internals of
Lemma~\ref{lem:fan}, the facts on normal cones, Minkowski's relation, the
identification of the computed primitive generators, and the summation step
(Section~\ref{sec:balance}); the equality-set fact and the orthogonality
test (Section~\ref{sec:pruning}); the induced metric, the two properties of
\(R_Q\), derivations of the scalar formulas
\eqref{eq:direct}--\eqref{eq:characters}, and closed/open reciprocity
(Section~\ref{sec:scalar}); the definition of the terms of~\eqref{eq:field}
for each certificate, the orbit invariance and the base of the coverage
chain (Section~\ref{sec:finite}); and Hadamard's
inequality in the proof of Theorem~\ref{thm:realization}.
\item One sentence of the first edition, on what the coverage verifier
checks, is made exact: the coverage pass infers the coverage of deleted
faces from the weighted incidence identities, and the complete nine-normal
scalar check looks up every deleted eight-face (Section~\ref{sec:finite}).
\item The verification section points to this edition's package, its
corrected verifier and its new roster-count check, and names the four
defects found in the first edition's verifier
(Section~\ref{sec:verification}).
\item The formal-verification subsection is rewritten from the status of
record of the Lean formalization (Section~\ref{sec:formal}).
\item The statement on AI assistance, and the acknowledgments.
\end{enumerate}

\end{document}

%% file: geometry-strengthening.tex
\subsection{Exact legal realization of retained branches}\label{sec:realization}
The support criterion has a constructive geometric converse, valid beyond
the rank-six certificate. Put \(m=(n-1)(n-2)/2\) and
\(T_n=\{(i,j)\in\Z_{\geq0}^2:i+j\leq n\}\), retaining every physical
rhombus on \(T_n\).

\begin{theorem}[Legal realization]\label{thm:realization}
Let \(n\geq3\), and let \(S\) contain \(q\) physical rows with independent
interior normals, where \(1\leq q\leq m\). Then \(\rank_x\cl(S)=q\) if
and only if there are a legal integral LR boundary and a compatible positive
generic original-row relaxation in which the selected physical branch \(S\)
defines a \(q\)-dimensional normal cell of positive actual
\((m-q)\)-face weight. The parent may be lower-dimensional or nonsimple.
The face uses the original saturated integer lattice.
\end{theorem}

\begin{proof}
Use the boundary convention of Section~\ref{sec:model}. For arbitrary \(n\),
the three types of rhombi, where all four points exist, are
\begin{align*}
A_{i,j}&=-h(i,j)+h(i+1,j)+h(i,j+1)-h(i+1,j+1),\\
B_{i,j}&=-h(i,j)+h(i,j+1)+h(i-1,j+1)-h(i-1,j+2),\\
C_{i,j}&=-h(i,j)+h(i-1,j+1)+h(i-1,j)-h(i-2,j+1).
\end{align*}
Define the three boundary words by successive differences along the same
horizontal, vertical and diagonal edges. Their trace is
\(|\lambda|=|\mu|+|\nu|\). Direct cancellation gives
\begin{align*}
\mu_i-\mu_{i+1}&=A_{i-1,0}+C_{i+1,0},\\
\lambda_j-\lambda_{j+1}&=A_{0,j-1}+B_{1,j-1},\\
\nu_j-\nu_{j+1}&=B_{n-j,j-1}+C_{n-j+1,j-1}.
\end{align*}
All words are therefore weakly decreasing. For integral heights set
\[
u=\max(0,-\mu_n),\qquad v=\max(0,-\lambda_n,u-\nu_n).
\]
Adding \(ui+vj-h(0,0)\) to \(h(i,j)\) changes the words to
\((\lambda+v,\mu+u,\nu+v-u)\), which are nonnegative integral partitions.
Every rhombus slack and the trace are unchanged. The fixed-boundary interior
lattice is translated by an integer vector.

Choose a rational relative-interior point of the universal face defined by
\(S\), clear its denominators by a positive integer scaling, and apply this
legalization. Write it as \((b,x_*)\), and set \(T=\cl(S)\).
Exactly the rows \(T\) are tight. In the fixed-boundary hive, the face cut
out by \(S\) has direction space \(\ker_{\R}N_T\): every \(T\)-row
vanishes on it, while sufficiently small displacements in either direction
of that kernel preserve every other strict inequality. Its dimension is
\(m-q\), with affine lattice \(x_*+\ker_{\Z}N_T\). This kernel is
saturated, directly from the integer matrix equations.

The hive is bounded. A recession direction \(d\) has zero boundary.
Summing \(A_{a,b}(d)\) over \(0\leq a<i,\ 0\leq b<j\) gives
\(-d(i,j)\), hence \(d(i,j)\leq0\). Also
\[
A_{i,j-1}(d)+B_{i+1,j-1}(d)
=2d(i,j)-d(i,j-1)-d(i,j+1)\geq0.
\]
Each vertical sequence is discretely concave with zero endpoints, so
\(d(i,j)\geq0\). The recession cone is therefore zero.

Take a rational right inverse \(Y\) of \(N_S\), put \(y_0=-Y\mathbf1\),
and initially let \(a_s=1\) on \(S\) and
\(a_r=\max(1,1-n_ry_0)\) otherwise. Multiply \(y_0\) and all \(a_r\)
by a common positive denominator, leaving \(Y\) unchanged. They are now
integral, with selected margins zero and off-\(S\) margins at least one.
Choose an integer \(M_0\) and define
\[
B=2^m,\quad C_* =\max_r\sum_{s\in S}|(n_rY)_s|,\quad
M_0>\max\{4B+4,2(C_*+1)\},\quad \tau=M_0^{-1}.
\]
In the fixed zero-based physical row order put
\[
d_r=a_r+\tau^{r+1},\qquad y=y_0-Y(\tau^{s+1})_{s\in S}.
\]
Every \(d_r>0\); on \(S\), \(n_sy+d_s=0\), and off \(S\),
\(n_ry+d_r>1/2\). Thus \(x_*+\eta y\) has exactly \(S\) tight in
\(P_b(\eta)=\{x:\rho_r(b,x)+\eta d_r\geq0\}\).

Each primitive integral circuit of the interior normals has coefficients
of magnitude at most \(B\): use signed maximal minors and Hadamard's
inequality, since every normal has Euclidean norm at most two. (Hadamard's
inequality bounds the absolute value of a determinant by the product of the
Euclidean norms of its rows: the determinant's absolute value is the product
of the lengths of the Gram--Schmidt vectors of the rows, and each of those is
at most the length of its row.) For such a
circuit \(c\), \(c\cdot a\) is an integer. If nonzero, the perturbation
has magnitude at most \(B\tau/(1-\tau)<1/2\) and cannot cancel it.
If zero, the first nonzero power of \(\tau\) dominates all later terms by
the same geometric-series estimate. Hence \(c\cdot d\ne0\), including
circuits of parallel physical rows.

An explicit compatible amplitude is any rational
\[
0<\eta<\frac{1}{8mB^2A_*},\qquad A_* =\max_r a_r+1.
\]
The relaxed polytope is nonempty, full-dimensional and bounded. For an
independent \(m\)-row basis, an originally negative slack has magnitude
at least \(1/B\), since its denominator divides the basis determinant.
Cofactors have magnitude at most \(2^{m-1}\); a normal has at most four
nonzero entries. The change in any slack is at most
\(\eta(2mB+1)A_*<1/(2B)\). Thus no infeasible limiting basis becomes
feasible. A dependent active set would contain a circuit satisfying
\(c\cdot\ell(b)+\eta c\cdot d=0\). The first term is integral;
genericity handles zero, and \(\eta|c\cdot d|<1\) handles a nonzero value.
The relaxation is simple, and every vertex cone lies in the normal cone
of its original limiting vertex. Its entire fan is compatible.

For \(\xi=\sum_{s\in S}t_sn_s\), with every \(t_s>0\), the original
minimizers are exactly the face defined by \(S\): a positive sum of its
nonnegative slacks vanishes precisely there. The selected normal cell thus
has the positive saturated volume of that actual face as its weight, with
zero-dimensional volume one. Necessity is the tight-row rank argument of
Lemma~\ref{lem:support}, which also applies to zero-dimensional faces.
\end{proof}

This identifies the existential geometric support of the criterion.
It does not make every retained field inequality individually necessary for
positivity: different fields, compatible refinements and cancellations remain
available.

\subsection{A short calculus for every rank-six closure}\label{sec:closure-calculus}
There is a compact certificate for the closure computation itself. Its
zero-based physical row order agrees with the original atlas.

\begin{theorem}[Positive closure calculus]\label{thm:closure-calculus}
Among the 45 rank-six rhombi, take all disjoint unit-coefficient identities
with two rows on each side and with three rows on each side. There are 30
and 72, respectively, counting reversal as the same identity. Add
\begin{align*}
C_{2,1}+B_{1,2}+A_{1,3}+A_{2,0}+C_{4,2}+B_{4,0}
={}&A_{0,2}+C_{2,3}+B_{2,0}\\
&+C_{4,0}+A_{3,1}+B_{3,2}.
\end{align*}
These 103 positive identities generate exact physical-row closure for every
subset of the 45 rows. The original 102-identity calculus first fails at
generating-set cardinality six.
\end{theorem}

An identity gives two implications: if all rows on one positive side vanish,
every row on the other side vanishes. The 206 set implications produce 564
distinct single-conclusion Horn clauses. Iteration adds at most 45 rows.
The displayed identity is a direct equality of all 28 height coefficients;
the individual equality is not asserted new in the literature.

\begin{proof}[Proof from the small exact certificate]
Let \(R(S)\) be rule closure, \(C(S)\) actual cone closure, and \(V(S)\)
closure on the 166 supplied feasible integral heights. Sound positive
identities and feasible heights give
\[
R(S)\subseteq C(S)\subseteq V(S).
\]
For each target \(r\), introduce Boolean variables for membership in a set
\(M\). Include \(\neg x_r\), all Horn implications, and for every supplied
height where \(\rho_r>0\), the clause
\(\bigvee_{i:\rho_i>0}x_i\). A satisfying assignment is exactly a
rule-closed \(M\) with \(r\in V(M)\setminus M\).

The certificate supplies nine representative reverse-unit-propagation
refutations, with 6,488 additions, and 45 exact variable transports of their
complete input clause sets. For an added clause, negate every literal and
unit-propagate the existing database; a contradiction proves that clause
is a consequence. Every representative ends in a checked empty clause.
Exact clause-set equality under a variable bijection transports
unsatisfiability. Hence \(V(M)=M\) for every rule-closed set. With
\(M=R(S)\), monotonicity gives \(C(S)\subseteq C(M)=M\), proving
\(C(S)=R(S)\).

The independent checker reconstructs every literal rhombus and enumerates
every short identity. It checks 2,884 identity coordinates and
7,470 feasibility slacks, regenerates each input formula, checks every proof
addition and verifies every target transport. It uses no SAT solver or
extreme-ray completeness oracle. The 254,843-byte certificate takes about
five seconds to check with the independent Python standard-library program.

For minimality, the old-rule-closed set
\(S=\{4,17,18,23,31,41\}\) has actual closure
\[
\{2,3,4,7,8,9,11,17,18,23,24,26,31,35,39,40,41,44\}.
\]
Its interior rank rises from six to eight. The new identity and old rules
force these rows; the sum of the feasible heights tight on \(S\) has exactly
this zero set, proving equality. Separately, all seeds of size zero through
five are checked. Their populations are
\(1,45,990,14190,148995,1221759\), totaling 1,385,980; each has equal
old-rule and feasible-witness closures, which now equal actual closure.
This proves minimum cardinality six, without uniqueness or a minimum-size
presentation claim.
\end{proof}

The sandwich argument also shows that summing feasible heights tight on
any seed gives an integral relative-interior witness for its exact closure.
Together with Theorem~\ref{thm:realization}, this gives a constructive
physical-branch interface. The large rational positivity field and its
local-scalar obligations remain separate.